\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[margin=1.05in,top=.85in,bottom=.85in]{geometry}
\usepackage{tikz,caption,needspace}
\definecolor{figink}{HTML}{293C47}
\definecolor{figblue}{HTML}{215D72}
\definecolor{figpale}{HTML}{E7EEF0}
\pdftrailerid{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Strict local heating in cold interacting spin chains},pdfauthor={Mark Gladden - Astra models}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\D}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\op}[1]{\lVert #1\rVert}
\newcommand{\ab}{\mathcal A}
\newcommand{\ve}{\varepsilon}
\newcommand{\temp}{\beta_*}
\newcommand{\proj}[1]{\lvert #1\rangle\langle #1\rvert}
\title{\bfseries Strict local heating in cold interacting spin chains}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Fix a positive integer \(r\). On every open qubit chain of length \(N\ge 2r(2r-1)\), we construct open families of nearest-neighbor Hamiltonians whose cold Gibbs states heat under every nonscalar jump supported on at most \(r\) consecutive sites. The heating rate per unit of centered squared noise strength has a positive lower bound. This bound, the temperature threshold and the allowed bond perturbation width depend on \(r\), not on \(N\). The families include connected chains with density interactions on every bond. A local variational estimate uses only the reference blocks meeting the energy observable and requires no spectral gap for the perturbed chain. No generator with positive activity from such jumps fixes the Gibbs state, even with an arbitrary coherent Hamiltonian. For stationary states we bound the local Gibbs error from below if, after centering, the noncommuting coherent terms have bounded interval length and bounded total strength per unit activity. A separate tetramer chain gives explicit constants for one-site and adjacent-pair jumps.
\end{abstract}

\section{The question}
Consider a chain of weakly linked four-spin blocks. A jump on a central pair stays within one block; a jump across a cut acts on two. Can both kinds of jump be forced to add energy at the Gibbs state, wherever they occur? If so, reservoirs with positive total activity cannot cancel their energy currents. We seek weak links that remain nonzero as the chain grows and allow interactions or disorder on every bond.

Strong local passivity means that a local quantum channel cannot extract energy. Frey, Funo and Hotta proved a finite-system criterion for eigenstate mixtures near a nondegenerate ground state of full Schmidt rank across the acted-on subsystem \cite{FFH}. Alhambra et al.\ gave an exact channel criterion; their Theorem~3 reaches arbitrarily large baths under clustering and a buffer-region spectral inequality \cite{Alh}. At fixed positive temperature the global ground-state weight of identical independent blocks tends to zero as their number grows. Here only the blocks meeting one observable enter the estimate (Fig.~\ref{fig:support}).

Gladden's generic signed-map rigidity for specified supports and finite-star samplers left the positive-rate passivity problem separate \cite[Sec.~8]{Star}. A six-qubit construction already gives a positive polynomial witness on all physical pairs; its interacting many-cell extension bounds generator output under target symmetries and two-body coherent control \cite[Table~1, Thms.~1--2]{Pairs}. Here the energy itself witnesses heating for each fixed \emph{consecutive} support length throughout cold bond neighborhoods. Our local error measures the distance of stationary marginals from Gibbs marginals, not generator output. We do not extend signed rigidity to all support lengths or exclude quasi-local samplers.

\clearpage
\section{A family at each prescribed support length}\label{sec:family}
Let \(X,Y,Z\) be Pauli matrices. An interval \(A\) consists of consecutive sites on the open spin-\(\frac12\) chain. A jump is any complex matrix on \(A\), tensored with the identity off \(A\). We work initially with its centered representative \(\tr_A L=0\). Define its activity and the adjoint dissipator by
\[
 q(L)=2^{-|A|}\tr_A L^\dagger L,\qquad
 \D_L^*(O)=L^\dagger O L-\tfrac12\{L^\dagger L,O\}.
\]
Identity padding leaves \(q\) unchanged. Write \(\rho=\rho_\beta(H)=e^{-\beta H}/\tr e^{-\beta H}\). All unmarked norms are operator norms; \(\|\cdot\|_1\) denotes the trace norm without a factor of one half.

Fix an integer \(r\ge1\) and write \(b=2r\). Tile the chain with consecutive blocks of sizes \(b\) and \(b+1\). Such a tiling exists for \(N\ge b(b-1)\): if \(N=bq+u\) with \(0\le u<b\), then \(q\ge u\) and one uses \(q-u\) short blocks and \(u\) long ones. Let
\[
 T_j=-\tfrac12(X_jX_{j+1}+Y_jY_{j+1}),\qquad n_j=(\id-Z_j)/2 .
\]
The reference \(H_0\) is the sum of \(T_j\) over bonds internal to a block, together with \((2r+2)^{-1}\sum_j n_j\) over sites in odd blocks. There is no reference cut bond. The field is essential on an odd block.

\begin{theorem}[Volume-independent bond width and heating]\label{thm:main}
For each \(r\) there exist explicit \(\delta,a,\temp>0\), depending only on \(r\), for which every such tiling has the following property. Put
\[
 H=H_0+\sum_{j=1}^{N-1}v_j,\qquad v_j=v_j^\dagger,\quad
 \operatorname{supp}v_j\subseteq\{j,j+1\},\quad \op{v_j}\le\delta .
\]
For every \(\beta\ge\temp\), every interval \(|A|\le r\), and every centered jump on \(A\),
\begin{equation}
 \tr\rho\,\D_L^*(H)\ \ge\ a\,q(L).                     \label{eq:heat}
\end{equation}
The allowed Hamiltonians contain a full-dimensional open set of connected chains with nonzero \(Z_jZ_{j+1}\) coefficients on every bond.
\end{theorem}

Here is one choice of constants. In the mixed tiling take \(d=2r+2\), \(g=1/d\), \(J_0=2\), \(M=4r+3\), and \(D=2^{4r+2}\). Define
\begin{align}
 \eta&=\frac{8^r12^{r(r-1)}}{d^{\,2r^2+r}},&
 B&=2^{r+1}(r+1),& a_0&=g(2\eta)^r, \nonumber\\
 t&=\frac{a_0}{4J_0 B},&
 \delta&=\min\left\{t,\frac{gt}{M(4+2t)}\right\},&
 a&=\frac{a_0}{4}.                                      \label{eq:constants}
\end{align}
Let \(k\) be the least nonnegative integer with \(2^k t^2\ge 3(D-1)\) and let \(\temp=2k/g\). When only even blocks are used (\(N=2rm\)), the same formulas hold with \(d=2r+1,\ g=2/d,\ J_0=1,\ M=4r+1,\ D=2^{4r}\). Neither choice claims a width or margin uniform in \(r\).

\begin{center}
\begin{minipage}{\linewidth}
\centering
\begin{tikzpicture}[x=.99cm,y=.58cm,font=\small\sffamily]
\node[anchor=east] at (-.55,0) {Reference blocks};
\draw[figink,line width=1pt] (0,0)--(1,0);
\draw[figink,line width=1pt] (1,0)--(2,0);
\draw[figink,line width=1pt] (2,0)--(3,0);
\draw[figink,line width=1pt] (4,0)--(5,0);
\draw[figink,line width=1pt] (5,0)--(6,0);
\draw[figink,line width=1pt] (6,0)--(7,0);
\draw[figink,line width=1pt] (7,0)--(8,0);
\draw[figink!65,densely dashed] (3.5,-.31)--(3.5,.47);
\node[anchor=south,font=\scriptsize\sffamily] at (3.5,.49) {cut};
\node[anchor=south,font=\scriptsize\sffamily] at (1.40,.49) {4 sites};
\node[anchor=south,font=\scriptsize\sffamily] at (6.2,.49) {5 sites};
\node[anchor=west] at (8.26,0) {$\cdots$};
\filldraw[draw=figink,line width=.75pt,fill=white] (0,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (1,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (2,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=figblue] (3,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=figblue] (4,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (5,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (6,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (7,0) circle[radius=2.8pt];
\filldraw[draw=figink,line width=.75pt,fill=white] (8,0) circle[radius=2.8pt];
\node[anchor=east] at (-.55,-0.76) {Jump $A$};
\draw[figblue,line width=1.2pt] (3,-0.63) -- (3,-0.76) -- (4,-0.76) -- (4,-0.63);
\node[anchor=east] at (-.55,-1.52) {Enlarged interval $I$};
\draw[figink,line width=1.2pt] (2,-1.39) -- (2,-1.52) -- (5,-1.52) -- (5,-1.39);
\node[anchor=east] at (-.55,-2.28) {Block closure $S$};
\draw[figink,line width=1.2pt] (0,-2.15) -- (0,-2.28) -- (8,-2.28) -- (8,-2.15);
\end{tikzpicture}

\captionsetup{hypcap=false}\captionof{figure}{From a jump to its block neighborhood. For $r=2$, the filled sites form a pair crossing the first cut in a $4,5,4$ tiling (third block not shown). Adding one site on each side gives $I$. In the variational comparison, $S$, the union of the two complete blocks meeting $I$, is reset to its reference ground state.}
\label{fig:support}
\end{minipage}
\end{center}

\section{Short marginals and reference heating}
Consider a single block with \(h\) sites, and write \(d'=h+1\). The open-chain Jordan--Wigner transform sends its hopping term to a one-particle tridiagonal matrix of off-diagonal entries \(-1\), second quantized on the full Fock space. The normalized modes and their energies are
\[
 U_{jk}=(2/d')^{1/2}\sin(jk\pi/d'),\qquad
 e_k=-2\cos(k\pi/d')+\mu,\quad 1\le k,j\le h ,
\]
where \(\mu=0\) for even \(h\), and \(\mu=1/d'\) for odd \(h\). For \(h=2r\), precisely the first \(r\) energies are negative, and the many-body gap is \(2\sin(\pi/(2d'))\ge 2/d'\). For \(h=2r+1\), the former zero mode now has energy \(1/d'\); the preceding energy is \(-2\sin(\pi/d')+1/d'\le-3/d'\). Thus in both cases the unique block ground state fills just the first \(r\) modes and the gap is at least the stated \(g\). The product ground state of \(H_0\) will be denoted by \(G\), with projector \(R\) and energy \(E_0\).

Let \(U_-\) contain the first \(r\) columns. For any \(r\) rows \(J\) put \(x_j=j\pi/d'\). Using \(\sin(kx)/\sin(x)\), a polynomial of degree \(k-1\) in \(\cos x\) with leading coefficient \(2^{k-1}\), the Vandermonde determinant gives
\[
 \big|\det (U_-)_{J}\big|^2
 =\left(\frac{2}{d'}\right)^r 2^{r(r-1)}
   \prod_{j\in J}\sin^2x_j
   \prod_{\substack{i<j\\i,j\in J}}(\cos x_i-\cos x_j)^2
 \ \ge\ \eta .
\]
Here the unsquared factors \(\sin x_j\) are at least \(2/d'\). The least adjacent cosine difference is at the end of the row. It satisfies
\[
 \cos(\pi/d')-\cos(2\pi/d')
 =2\sin(3\pi/(2d'))\sin(\pi/(2d'))\ge 6/(d')^2 .
\]
Both estimates follow from the chord bound for sine, and \(d'\le d\). As \(P=U_-U_-^\dagger\) is a projection, all eigenvalues of \(P_J\) are at most one. Its least eigenvalue is therefore at least \(\det P_J\ge\eta\). Interlacing gives the same lower bound for smaller restrictions. Multiplication by alternating signs on sites takes the filled modes to the reflected modes \(k\mapsto d'-k\). These are unfilled in both block types. For the diagonal sign matrix \(U_{\chi}=\mathrm{diag}((-1)^j)_j\) on this block, \(\id-P\ge U_{\chi}P U_{\chi}^\dagger\). Compression commutes with that diagonal conjugation, so \(\id-P_J\ge\eta\id\) on the same restrictions.

For a contiguous segment \(C\) of at most \(r\) sites inside one block, the Slater determinant restricted to \(C\) has occupations given by the eigenvalues of \(P_C\). To see the corresponding \emph{spin} marginal, start the Jordan--Wigner strings at the left end of \(C\). Odd expectations vanish by parity, and exterior strings cancel in even products. Diagonalizing \(P_C\) then gives independent occupations: Wick's determinant formula agrees on every normal-ordered monomial with the product of the single-mode diagonal states. Every eigenvalue of \(R_C\) is thus a product of \(|C|\) factors, each at least \(\eta\). An interval of length at most \(r\) crossing a cut is instead a product of two such spin marginals. This proves \(R_A\ge\eta^{|A|}\id\) for every interval \(A\) of length at most \(r\), without treating a disconnected spin region as a Gaussian subsystem.

Minimizing the squared norm of \((L-z\id)G\) over complex \(z\), and using \(\tr_A L=0\), gives
\[
 \operatorname{Var}_G(L)\ge\eta^{|A|}\min_z\tr_A(L-z\id)^\dagger(L-z\id)
   =(2\eta)^{|A|}q(L)\ge(2\eta)^r q(L).
\]
Here \(2\eta\le1\) since both \(P_C\) and its complement are bounded below by \(\eta\) on one site. In particular
\begin{equation}
 \tr R\,\D_L^*(H_0)
 =\langle LG,(H_0-E_0)LG\rangle\ge g\operatorname{Var}_G(L)\ge a_0q(L).
 \label{eq:ref}
\end{equation}

\Needspace{10\baselineskip}
\section{A local reset and the interacting state}
\begin{lemma}[Reset on a block neighborhood]\label{lem:reset}
Let \(\rho\) be the Gibbs state at \(\beta>0\) of a finite-dimensional \(H=H_S+H_E+W\) on \(S\otimes E\), where the first two terms act only on their named factors, with a unit vector \(G_S\) satisfying \(H_S G_S=0\) and \(H_S\ge g(\id-\proj{G_S})\), \(g>0\). Let \(d_S=\dim S\ge2\), \(w=\op W<g/2\), and \(p=1-\langle G_S,\rho_S G_S\rangle\). Then
\begin{equation}
 p\le\max\left\{\left(\frac{4w}{g-2w}\right)^2,\
     e(d_S-1)e^{-\beta g/2}\right\},\qquad
 \op{\rho_S-\proj{G_S}}_1\le2\sqrt p .                  \label{eq:reset}
\end{equation}
\end{lemma}
\begin{proof}
Use natural logarithms and measure entropy in nats. In the Gibbs variational principle compare \(\rho\) with \(\tau=\proj{G_S}\otimes\rho_E\). Their exterior energies agree. Subadditivity yields
\[
 gp\le\tr H_S\rho_S\le w\op{\tau-\rho}_1+\beta^{-1}S(\rho_S).
\]
For \(P=\proj{G_S}\otimes\id\), \(\|\rho-P\rho P\|_1\le2\sqrt p\). Indeed for a purification and its unnormalized projection the norm of the difference of the rank-one operators is \(\sqrt{4p-3p^2}\), and partial trace contracts the norm. Furthermore \(\tau-P\rho P=\proj{G_S}\otimes\tr_S[(\id-P)\rho(\id-P)]\) is positive of trace \(p\). Pinching \(\rho_S\) into the ground and excited subspaces gives \(S(\rho_S)\le h_2(p)+p\log(d_S-1)\le p\log(e(d_S-1)/p)\) for \(p>0\). Therefore
\[
 gp\le w(2\sqrt p+p)+\beta^{-1}p\log(e(d_S-1)/p).
\]
For \(p=0\) the claim is immediate. For \(p>0\) above the first threshold in \eqref{eq:reset}, the first term is less than \(gp/2\); rearrangement gives the second threshold. Finally purify \(\rho_S\) and compare to its \emph{normalized} projection onto \(G_S\) on \(S\). The overlap is \(\sqrt{1-p}\), giving the stated trace bound by contraction (the case \(p=1\) is immediate).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Represent \(H_0\) as a sum of bonds of norm at most \(J_0\). On an odd block assign the first site's field to its first bond and every other site's field to its left bond. A bond receives at most two fields and has norm at most \(1+2/d\le2\). There are no fields on cuts. Write \(Q=\D_L^*(H_0)\). Only the at most \(r+1\) bonds touching \(A\) contribute; the norm cost of each is at most \(2\|L\|^2\) times its bond norm and \(\|L\|^2\le 2^r q(L)\). Hence
\begin{equation}
 \op Q\le J_0 Bq(L),\qquad
 \|\D_L^*(H-H_0)\|\le B\delta q(L).                       \label{eq:norm}
\end{equation}
Let \(I\) be \(A\) enlarged by one site on both sides, truncated at the ends. This interval (Fig.~\ref{fig:support}) supports \(Q\) and has length at most \(r+2\). To meet three reference blocks an interval must contain at least \(2r+2\) sites. Thus the closure \(S\) of \(I\) under complete blocks contains at most two blocks, \(\dim S\le D\), with at most \(M\) bonds touching it. Shift each reference block energy to give ground energy zero. In Lemma~\ref{lem:reset} take \(H_S\) to be the full reference blocks in \(S\), keep all exterior reference and perturbing terms in \(H_E\), and put only the remaining perturbing terms in \(W\). Now \(w\le M\delta\), \(g-2w>0\), and \(4w/(g-2w)\le t\). The thermal term is at most \(3(D-1)2^{-k}\le t^2\). Thus \(\|\rho_I-R_I\|_1\le 2t\), irrespective of the exterior's size or correlations. Combining \eqref{eq:ref} and \eqref{eq:norm},
\[
 \tr\rho\,\D_L^*(H)\ge [a_0-2t J_0B-B\delta]q(L)\ge(a_0/4)q(L).
\]
Here \(2tJ_0B=a_0/2\) and \(B\delta\le Bt=a_0/(4J_0)\). The first loss is the change of state tested against \(Q\); the second is the change of the energy observable.

For a connected open set put \(\lambda=\delta/4\). Add \(\lambda Z_jZ_{j+1}\) on every bond and \(\lambda T_j\) on each cut. Around this center allow arbitrary further bond matrices of norm \(<\delta/8\). Even at a cut the total perturbation has norm \(<5\delta/8\). The absolute value of every normalized Pauli coefficient is at most the operator norm. The new \(ZZ\) coefficient everywhere exceeds \(\delta/8\), and the cut \(XX\) coefficient, initially \(-\delta/8\), cannot vanish. The \(ZZ\) terms are density interactions in the conventional Jordan--Wigner variables. Bond matrices map linearly onto the space of physical nearest-neighbor coefficients; this surjection takes open sets to open sets in that space. No symmetry of the reference is imposed on these variations.
\end{proof}

\section{Exact stationarity versus local stationary error}
Consider a finite sum \(\cL(\omega)=-i[K,\omega]+\sum_\mu\D_{L_\mu}(\omega)\), with \(\D_L\) the trace adjoint of \(\D_L^*\). Each jump must fit in an interval of at most \(r\) sites; these intervals may overlap. Replacing each by its centered representative changes the dissipator by a Hamiltonian commutator, absorbed into \(K\): for \(V=L+z\id\), the cross term is \([\bar zL-zL^\dagger,\omega]/2\). All coherent restrictions below refer to the \emph{post-gauge} \(K\). Set \(\ab=\sum_\mu q(L_\mu)\), for the chosen localized representation, and \(J=J_0+\delta\).

At the exact Gibbs target \([\rho,H]=0\), so \(\tr\rho\,i[K,H]=0\) for \emph{every} Hermitian \(K\), without a norm or support restriction. Positivity allows \eqref{eq:heat} to be summed. In particular,
\[
 \tr H\cL(\rho)\ge a\ab,\qquad
 \|\cL(\rho)\|_1\ge \frac{a\ab}{(N-1)J}.
\]
The defect estimate uses the original bond decomposition \(\|H\|\le(N-1)J\), before shifting block energies in the reset proof. If \(\ab>0\), no such generator fixes \(\rho\), whatever its coherent Hamiltonian. Sums inside a \emph{single} jump can generate cross terms. Such a jump must itself fit inside one allowed interval. A related finite-channel formulation follows by writing a channel on \(A\) with Kraus matrices \(V_i\). Because \(\sum_i V_i^\dagger V_i=\id\), its energy increment is the sum of the dissipator increments at \(\rho\). Centering each \(V_i\) bounds that increment below by \(a[1-\sum_i|\tr_A V_i/2^{|A|}|^2]\); the sum is the entanglement fidelity \(F_e\) for the maximally mixed input. The factor \(1-F_e\) itself is not new: on a local space of dimension \(d_A\) it equals \(d_A^{-2}\) times the superoperator trace of the identity channel minus the channel. That same trace appears in the energy estimates of \cite[App.~D, Eqs.~(54)--(56); App.~E, Eq.~(84)]{Alh}. Their Eq.~(84) gives a buffer-system margin before comparison with the full system. Here the coefficient holds uniformly on the constructed bond neighborhoods.

The exact-target cancellation by commutation need not hold at a stationary approximation \(\sigma\). Suppose now that \(\cL(\sigma)=0\), \(\ab>0\), and
\[
 K=K_{\rm c}+\sum_Z k_Z,\qquad [K_{\rm c},H]=0,\qquad
 C=\sum_Z\|k_Z\|,
\]
where each \(k_Z\) is supported inside an interval of at most \(s\) sites. Define \(\ve_\ell=\max_{|I|\le\ell}\|\sigma_I-\rho_I\|_1\) over intervals, with \(\ell=\max(r+2,s+2)\). Then
\begin{equation}
 \ve_\ell\ \ge\ \frac{a}{JB+2J(s+1)C/\ab}.              \label{eq:local}
\end{equation}
Indeed \(\tr(\rho-\sigma)\cL^*H=\tr\rho\cL^*H\ge a\ab\). Each jump contributes an observable of norm at most \(JBq(L)\) on its enlarged support. Each \(i[k_Z,H]\) meets at most \(s+1\) energy bonds and has norm at most \(2J(s+1)\|k_Z\|\) on its enlarged interval. Bounding their expectation differences by \(\ve_\ell\) times these norms proves \eqref{eq:local}. If \(K=K_{\rm c}\), windows of length \(r+2\) suffice. The lower bound is independent of volume at fixed \(s,C/\ab\); merely bounding the \emph{number} of sites of a widely separated coherent term would not bound the interval it meets.

\clearpage
\section{A four-spin reference with explicit pair constants}\label{sec:tetra}
For \(N=4m\), use \(S_j=X_jX_{j+1}+Y_jY_{j+1}+Z_jZ_{j+1}\) and
\[
 H_0=\frac16\sum_{b=0}^{m-1}(S_{4b+1}+2S_{4b+2}+S_{4b+3}),\qquad
 \delta=\frac1{50000},\quad \beta\ge200 .
\]
\begin{theorem}\label{thm:tet}
For arbitrary Hermitian bond perturbations \(\|v_j\|\le\delta\), every centered jump on one or two consecutive sites has \(\tr\rho\,\D_L^*H\ge q(L)/32\). If a generator made from such jumps has positive activity and its post-gauge coherent Hamiltonian commutes with \(H\), every stationary state differs from the Gibbs state by at least \(1/513\) in trace norm on some interval of at most four sites.
\end{theorem}
\begin{proof}
For the unscaled block \(F=S_1+2S_2+S_3\) the characteristic polynomial is
\[
 (x+8)x^4(x-4)^5(x^2+4x-16)^3 .
\]
For an explicit check, \(S_j=2\,\mathrm{Swap}_{j,j+1}-\id\). In the sectors of Hamming weight \(0,1,2,3,4\), the characteristic factors are respectively \(x-4\), \(x(x-4)u\), \(x^2(x+8)(x-4)u\), \(x(x-4)u\), \(x-4\), where \(u=x^2+4x-16\). The unique ground vector has coefficients \((1,-2,1,1,-2,1)/\sqrt{12}\) on the words \(0011,0101,0110,1001,1010,1100\), zero elsewhere. Direct substitution gives eigenvalue \(-8\). The gap of \(F/6\) is \(1-\sqrt5/3>1/4\); use \(g=1/4\). Partial trace of this vector's projector gives \(\id/2\) on each site and \(\id/12+(2/3)\proj{\psi^-}\) on every internal adjacent pair, with \(\psi^-=(\ket{01}-\ket{10})/\sqrt2\). Across a cut the pair has marginal \(\id/4\) (Fig.~\ref{fig:spectra}). The variance factor in \eqref{eq:ref} is at least \(2^{|A|}\lambda_{\min}(R_A)q(L)\). Multiplying by \(g=1/4\) gives at least \(q(L)/12\) inside one block (including single sites), and \(q(L)/4\) for a crossing pair.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[x=.73cm,y=.58cm,font=\small\sffamily]
\node[anchor=east] at (-.35,1) {Adjacent in one block};
\filldraw[fill=figblue,draw=figink,line width=.45pt] (0,0.58) rectangle (9,1.42);
\node[text=white,inner sep=0pt,font=\scriptsize\sffamily] at (4.5,1) {3/4};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (9,0.58) rectangle (10,1.42);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (9.5,1) {1/12};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (10,0.58) rectangle (11,1.42);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (10.5,1) {1/12};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (11,0.58) rectangle (12,1.42);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (11.5,1) {1/12};
\node[anchor=east] at (-.35,-0.15) {Adjacent across a cut};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (0,-0.57) rectangle (3,0.27);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (1.5,-0.15) {1/4};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (3,-0.57) rectangle (6,0.27);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (4.5,-0.15) {1/4};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (6,-0.57) rectangle (9,0.27);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (7.5,-0.15) {1/4};
\filldraw[fill=figpale,draw=figink,line width=.45pt] (9,-0.57) rectangle (12,0.27);
\node[text=figink,inner sep=0pt,font=\scriptsize\sffamily] at (10.5,-0.15) {1/4};
\end{tikzpicture}
\caption{Spectra of adjacent two-site marginals in the tetramer reference ground state. Segment widths show the eigenvalues as fractions of each bar. An internal adjacent pair has a singlet eigenvalue of $3/4$; a pair crossing a cut is a product of two maximally mixed spins. The different smallest eigenvalues enter the two variance bounds.}
\label{fig:spectra}
\end{figure}

For the reset take \(S\) to be just the block or blocks meeting \(A\). This smaller closure supports \(Q=\D_L^*H_0\): reference bonds on cuts vanish, even when \(A\) touches a block end. Perturbations on those cuts do not vanish and must still be counted. The internal bond norms, in order, are \(1/2,1,1/2\). Inside one block the sum of touching reference norms is at most \(2\). At a cut only the outer internal bond on either side can contribute, with sum \(1\). With \(\|L\|^2\le4q(L)\) this gives the following budgets:
\begin{center}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
& & \multicolumn{2}{c}{Upper bounds} & Lower bound\\
\cmidrule(lr){3-4}\cmidrule(l){5-5}
Jump location & $\dim S$ & $w/\delta$ & $\|Q\|/q(L)$ &
Reference margin$/q(L)$\\
\midrule
Within one block & 16 & 5 & 16 & $1/12$\\
Straddling a cut & 256 & 9 & 8 & $1/4$\\
\bottomrule
\end{tabular}
\end{center}
\noindent For the two rows the reset ratio \(4w/(g-2w)\) is bounded respectively by \(20\delta/(1/4-10\delta)=2/1249<1/624\) and \(36\delta/(1/4-18\delta)<1/200\). The thermal term is less than \(45/2^{25}<1/624^2\) or \(765/2^{25}<1/200^2\), respectively. Thus the reference observable loses at most \(32q(L)/624\) or \(16q(L)/200\). At most three perturbing bonds meet a jump; their adjoint cost is at most \(24\delta q(L)\). Both residual margins exceed \(1/32\):
\[
 \frac1{12}-\frac{32}{624}-24\delta>\frac1{32},
 \qquad \frac14-\frac{16}{200}-24\delta>\frac1{32}.
\]
Since \(\|\D_L^*H\|\le(16+24\delta)q(L)\), the argument of \eqref{eq:local} gives
\[
 \ve_{\max(4,s+2)}\ge
 \frac{1/32}{16+24\delta+2(1+\delta)(s+1)C/\ab}.
\]
In the commuting case \(32(16+24\delta)<513\), with no coherent observable to enlarge the four-site windows. This proves the claim.
\end{proof}

To obtain a connected open subfamily here, add \((\delta/6)S_j\) at every cut and then vary every bond by an arbitrary Hermitian matrix of norm \(<\delta/8\). The cut center has norm \(\delta/2\), and its \(XX,YY,ZZ\) coefficients stay positive. The internal \(ZZ\) coefficients also remain positive. These explicit constants are specific to this tetramer reference, pair jumps and lengths \(4m\).

The results concern stationary energy balance, not preparation time or mixing. They do not assert a single Hamiltonian family working at every support length, a dense class of all interactions, or a bound on the perturbed many-body gap. The limiting step is local: making a short jump costs energy on the reference blocks, and weak perturbations touching those blocks cannot remove that cost.

\section*{Relation to earlier results}
On interacting fermion rings near the free point, Gladden used conserved charges to exclude nonscalar stationary noise of any prescribed jump range on sufficiently long rings, even with unrestricted coherent control \cite[Lemma~4, Secs.~4 and~8]{Fermion}. Strict KMS symmetry gives a sharp support threshold on open Ising chains \cite[Thm.~1]{Ising}. Here energy witnesses heating on every allowed spin interval under independent bond variations; no reversibility is assumed. Sarma et al.\ bound global error in leading-order steady-state populations by a residual \cite[Lemma~1, Eq.~(37)]{Sarma}; \eqref{eq:local} instead detects an error on a short spin interval. The channel fidelity identity is Schumacher's \cite{Schumacher}.

The even-block sine determinant in Sec.~3 is the transpose of the open-chain overlap evaluated by T\'avora, Torres-Herrera and Santos \cite[Apps.~B--C]{Tavora}; the odd grid uses the same determinant identity. The marginal spectrum uses Peschel's free-fermion formula \cite{Peschel}. The reset estimate in Lemma~\ref{lem:reset} can also be obtained from the Araki--Sewell energy--entropy balance inequality \cite{AS}; see the scalar form in \cite[Suppl., Thm.~2.1, Eq.~(18)]{FFS}. Our variational proof needs no clustering. For Gibbs stability under decay of correlations, see Capel et al.\ \cite{Capel}.

Haraldsen, Barnes and Musfeldt solved the isolated linear tetramer with variable central exchange \cite{Haraldsen}. At our $1{:}2{:}1$ ratio, Wells et al.'s pair relations and Werner form give all three identical adjacent marginals, with singlet weight $3/4$ \cite[Secs.~III--IV]{Wells}. Neither the block spectrum nor these marginals are new. They enter Theorem~\ref{thm:tet} through the gap and variance bounds. The bounds in \eqref{eq:constants} are only sufficient: the certified width and rate shrink very rapidly with support length.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}